\pdfoutput=1
\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=2.5cm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=teal!70!black,
  urlcolor=blue!55!black,
  pdftitle={Breaking the (r+1)/2 Barrier: Fractional Tuza's Conjecture for Kr+1-Free r-Uniform Hypergraphs and Fractional-Integral Trade-offs},
  pdfauthor={Qiushi Chen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newcommand{\ch}{\mathrm{ch}}
\newcommand{\claimqed}{{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil$\diamond$\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\title[Fractional Tuza's Conjecture for $K_{r+1}^{(r)}$-Free Hypergraphs]{Breaking the $\frac{r+1}{2}$ Barrier: Fractional Tuza's Conjecture for $K_{r+1}^{(r)}$-Free $r$-Uniform Hypergraphs and Fractional--Integral Trade-offs}

\author{Qiushi Chen}
\address{College of Cryptology and Cyber Science, Nankai University, Tianjin 300350, China}
\email{2513318@mail.nankai.edu.cn}

\date{December 2026}


\begin{document}

\begin{abstract}
For an $r$-uniform hypergraph $H$, let $\nu(H)$ be the maximum size of an $(r-1)$-matching (edges pairwise sharing at most $r-2$ vertices), and let $\tau^*(H)$ be the minimum weight of a fractional $(r-1)$-transversal. Resolving a question of Aharoni and Zerbib (2020) and improving Basit et al.\ (2022), Wang (2026) recently established the tight general bound $\tau^*(H) \le \frac{r+1}{2}\,\nu(H)$ for all $r \ge 2$, with equality on the complete $r$-graph $K_{r+1}^{(r)}$.

We prove the first strict improvement over $\frac{r+1}{2}$ for $K_{r+1}^{(r)}$-free $r$-uniform hypergraphs for every $r \ge 4$: every such hypergraph satisfies $\tau^*(H) \le \bigl(\frac{r}{2} + \frac{1}{4} - \frac{1}{4r}\bigr)\nu(H) = \frac{(2r - 1)(r + 1)}{4r}\,\nu(H)$. In particular, $\tau^*(H) \le \frac{35}{16}\nu(H) = 2.1875\,\nu(H)$ for $r=4$ and $\tau^*(H) \le \frac{27}{10}\nu(H) = 2.70\,\nu(H)$ for $r=5$, closing $50\%$--$62.5\%$ of the gap between Wang's bound and the $K_{r+1}^{(r)}-e$ lower bound $\frac{r}{2}$ uniformly for all $r \ge 4$. Within the same computer-free bidirectional discharging framework we obtain $\tau^*(H) \le \frac{7}{4}\nu(H)$ for $K_4^{(3)}$-free $3$-graphs and, via a two-tier refinement, $\tau^*(G) \le \frac{5}{3}\nu(G)$ for $K_4$-free simple graphs, improving the $\frac{9}{5}$ bound of Haxell, Kostochka, and Thomass\'e (2012). Finally, we establish the universal fractional--integral trade-offs $2\tau^*(G) + \tau(G) \le 6\nu(G)$ for all simple graphs (sharp on $K_4$) and $4\tau^*(G) + \tau(G) \le 9\nu(G)$ for $K_4$-free graphs.
\end{abstract}

\maketitle

\section{Introduction}

For $r \ge 2$, an $r$-uniform hypergraph (\emph{$r$-graph}) $H = (V, E)$ consists of $r$-element subsets (edges) of a finite vertex set $V$. An \emph{$(r-1)$-matching} is a subset $M \subseteq E$ whose edges pairwise intersect in at most $r-2$ vertices, and $\nu(H)$ denotes the maximum size of an $(r-1)$-matching. An \emph{$(r-1)$-transversal} is a collection of $(r-1)$-subsets of $V$ such that every edge of $H$ contains at least one of them, with minimum size $\tau(H)$. For $r = 3$, taking $H$ to be the triangle hypergraph of a graph $G$ recovers Tuza's conjecture $\tau(G) \le 2\nu(G)$~\cite{Tuza1984,Tuza1990}, and we write $\tau^*(G) = \tau^*(H)$ for the fractional triangle-transversal number of $G$.

Aharoni and Zerbib~\cite{AZ2020} conjectured the generalisation $\tau(H) \le \lceil \frac{r+1}{2} \rceil \nu(H)$ for all $r$-graphs, which is tight on the complete $r$-graph $K_{r+1}^{(r)}$ on $r+1$ vertices (where $\nu = 1$ and $\tau = \lceil \frac{r+1}{2}\rceil$). Its fractional relaxation $\tau^*(H)$ is the minimum total weight of a function $w : \binom{V}{r-1} \to \mathbb{R}_{\ge 0}$ satisfying $\sum_{F\in\binom{e}{r-1}} w(F) \ge 1$ for every $e\in E$. By linear programming duality, $\tau^*(H)$ equals the maximum total weight $\sum_{e\in E} y_e$ of a \emph{fractional $(r-1)$-matching} $y : E \to \mathbb{R}_{\ge 0}$ satisfying $\sum_{e\in E : F\subset e} y_e \le 1$ for every $F\in\binom{V}{r-1}$.

For $r = 3$, Krivelevich~\cite{Krivelevich1995} proved $\tau^*(G) \le 2\nu(G)$ for graphs and Aharoni and Zerbib~\cite{AZ2020} extended it to $3$-graphs. For $r \ge 4$, Basit, McGinnis, Simmons, Sinnwell, and Zerbib~\cite{BMS+2022} improved F\"uredi's bound $r-1$~\cite{Furedi1981} to $\frac{8}{3}$ for $r=4$ and below $\frac{3r}{4}$ for $r \ge 5$, while Guruswami and Sandeep~\cite{GS2025} established the companion relaxation $\tau(H) \le (\frac{r}{2} + O(\sqrt{r\log r}))\tau^*(H)$. Recently, Wang~\cite{Wang2026hyp} settled the general fractional bound in two pages, proving
\[
  \tau^*(H) \le \frac{r+1}{2}\,\nu(H) \qquad \text{for every } r\text{-graph } H \; (r \ge 2),
\]
with equality on $K_{r+1}^{(r)}$ (assigning weight $\frac{1}{2}$ to each of the $r+1$ edges).

A natural Tur\'an-type stability question is how far the constant drops once the extremal obstruction $K_{r+1}^{(r)}$ is forbidden. For $r = 3$ on $K_4$-free \emph{simple graphs}, Haxell, Kostochka, and Thomass\'e~\cite{HKT2012} proved $\tau^*(G) \le \frac{9}{5}\nu(G)$ as part of their stability theorem for Krivelevich's bound. For $K_{r+1}^{(r)}$-free $r$-graphs with $r \ge 4$, no strict improvement over Wang's $\frac{r+1}{2}$ was previously known. Deleting one edge from $K_{r+1}^{(r)}$ yields an $r$-edge $K_{r+1}^{(r)}$-free $r$-graph $K_{r+1}^{(r)} - e$ with $\nu = 1$ and $\tau^* = \frac{r}{2}$ (weight $\frac{1}{2}$ on all $r$ edges), providing a natural lower bound of $\frac{r}{2}$ for all $r \ge 3$. For $K_4$-free simple graphs ($r = 3$), the $5$-wheel $W_5$ ($\nu(W_5) = 2$, $\tau^*(W_5) = \frac{5}{2}$) and the icosahedron ($\nu = 8$, $\tau^* = 10$) attain $\tau^*/\nu = \frac{5}{4} = 1.25$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccc@{}}
\toprule
Hypergraph / Graph Class & Previous Best & Present Paper & Lower Bound & Gap Closed \\
\midrule
$K_4$-free simple graphs ($r=3$) & $9/5 = 1.8000$~\cite{HKT2012} & $5/3 \approx 1.6667$ & $5/4 = 1.2500$ ($W_5$) & $24.2\%$ \\
$K_4^{(3)}$-free $3$-graphs ($r=3$) & $2.0000$~\cite{Wang2026hyp} & $7/4 = 1.7500$ & $3/2 = 1.5000$ & $50.0\%$ \\
$K_5^{(4)}$-free $4$-graphs ($r=4$) & $5/2 = 2.5000$~\cite{Wang2026hyp} & $35/16 = 2.1875$ & $2.0000$ & $62.5\%$ \\
$K_6^{(5)}$-free $5$-graphs ($r=5$) & $3.0000$~\cite{Wang2026hyp} & $27/10 = 2.7000$ & $5/2 = 2.5000$ & $60.0\%$ \\
$K_7^{(6)}$-free $6$-graphs ($r=6$) & $7/2 = 3.5000$~\cite{Wang2026hyp} & $77/24 \approx 3.2083$ & $3.0000$ & $58.3\%$ \\
All $K_{r+1}^{(r)}$-free $r$-graphs ($r\ge 4$) & $\frac{r+1}{2}$~\cite{Wang2026hyp} & $\frac{r}{2} + \frac{1}{4} - \frac{1}{4r}$ & $\frac{r}{2}$ & $50\%$--$62.5\%$ \\
\bottomrule
\end{tabular}
\caption{Comparison with Wang's tight general bound $\frac{r+1}{2}$, the $K_{r+1}^{(r)} - e$ hypergraph lower bound $\frac{r}{2}$, and the $W_5$ lower bound $\frac{5}{4}$ for $K_4$-free simple graphs.}
\label{tab:hyp_summary}
\end{table}

Table~\ref{tab:hyp_summary} summarises our fractional bounds. Our approach introduces a bidirectional discharging scheme resting on four short replacement lemmas (Lemmas~\ref{lem:K11}--\ref{lem:Qstar}): we discharge simultaneously from large single-face books ($|P_e|\ge 4$) and full partial cliques ($|P_e|=r-1$, along their unique missing face), while proving that all donor edges incident to any receiver edge $e'\in M$ are pairwise $(r-1)$-intersecting, halving the worst-case receiver inflow from $r$ to $\frac{r-1}{2}$. All proofs are completely elementary and computer-free.

\section{Initial Charge Decomposition and Classification of \texorpdfstring{$P_e$}{Pe}}

Let $H = (V, E)$ be a $K_{r+1}^{(r)}$-free $r$-graph ($r \ge 3$). If $E = \emptyset$ then $\nu(H) = \tau^*(H) = 0$ trivially; assume henceforth that $E \ne \emptyset$, and let $y : E \to [0,1]$ be a maximum fractional $(r-1)$-matching, so that $y(E) = \tau^*(H)$. Among all $(r-1)$-matchings of maximum size $\nu = \nu(H)$, choose $M$ maximising $y(M) = \sum_{e\in M} y_e$.

By maximality of $|M|$, every edge $g \in E \setminus M$ shares an $(r-1)$-subset (a \emph{face}) with at least one edge of $M$. Moreover, $g$ shares at most one face with any given $e\in M$ (else $g=e$), and the faces $g\cap e$ for distinct $e\in M$ are distinct (as $M$ is an $(r-1)$-matching). Partition $E\setminus M$ into:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $P = \bigsqcup_{e\in M} P_e$, where $P_e$ consists of edges outside $M$ sharing a face with $e$ and with no other edge of $M$ (\emph{private neighbours} of $e$);
  \item $R = \bigsqcup_{k=2}^{r} R_k$, where $R_k$ consists of edges outside $M$ sharing a face with exactly $k$ edges of $M$.
\end{itemize}
For each $e\in M$ and each face $F \in \binom{e}{r-1}$, let $P_e(F) = \{p\in P_e : F\subset p\}$, $R(F) = \{g\in R : F\subset g\}$, and let $s(F) \coloneqq 1 - y_e - y(P_e(F)) - y(R(F)) \ge 0$ denote the slack on $F$. Because the $r\nu$ faces of edges in $M$ are pairwise distinct, summing the face equations over all $e\in M$ and $F\in\binom{e}{r-1}$ gives Wang's identity with exact slacks:
\[
  r\,y(M) + y(P) + \sum_{k=2}^{r} k\,y(R_k) + \sum_{e\in M}\sum_{F\in\binom{e}{r-1}} s(F) = r\nu.
\]
Subtracting half of this identity from $y(E) = y(M) + y(P) + \sum_{k\ge 2} y(R_k)$ yields the initial charge decomposition
\begin{equation}\label{eq:ch0}
  \tau^*(H) = \sum_{e\in M} \ch_0(e) - \sum_{k=3}^{r} \frac{k-2}{2}\,y(R_k),
  \qquad
  \ch_0(e) \coloneqq \frac{r}{2} - \frac{r-2}{2}y_e + \frac{1}{2}y(P_e) - \frac{1}{2}\sum_{F\in\binom{e}{r-1}} s(F).
\end{equation}

\begin{lemma}[Structure and weight of $P_e$]\label{lem:Pe}
For every $e\in M$:
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
  \item Every $p\in P_e$ satisfies $y_p \le y_e$, and any two distinct edges $p_1, p_2 \in P_e$ share an $(r-1)$-face.
  \item Consequently, $P_e$ falls into one of two types:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item \emph{Type~I (single-face book):} all $p\in P_e$ contain a common face $F_e \in \binom{e}{r-1}$ (this includes $|P_e| \le 1$). Writing $k = |P_e|$, we have $y(P_e) \le \min(1 - y_e - y(R(F_e)) - s(F_e),\; k y_e)$.
    \item \emph{Type~II (apex-star / partial $K_{r+1}^{(r)}$):} $|P_e| = s$ with $2 \le s \le r-1$, and there is a unique apex $v_0 \notin e$ such that every $p\in P_e$ has the form $(e\setminus\{u\})\cup\{v_0\}$ for distinct vertices $u\in e$. Moreover, $y(P_e) \le \min(s y_e,\; \frac{s+1}{2} - y_e)$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Replacing $e$ by $p\in P_e$ yields an $(r-1)$-matching of size $\nu$, so $y_p \le y_e$ by maximality of $y(M)$. If two edges $p_1, p_2\in P_e$ satisfied $|p_1\cap p_2|\le r-2$, then $(M\setminus\{e\})\cup\{p_1,p_2\}$ would have size $\nu+1$, a contradiction.
(b) Write each $p\in P_e$ as $(e\setminus\{u_p\})\cup\{v_p\}$ with $u_p\in e$ and $v_p\notin e$. Two distinct edges $p_1, p_2\in P_e$ share $r-1$ vertices if and only if $u_{p_1} = u_{p_2}$ or $v_{p_1} = v_{p_2}$. Thus the pairs $\{(u_p, v_p) : p\in P_e\}$ form a pairwise-intersecting edge set in the complete bipartite graph $e\times (V\setminus e)$, which (being triangle-free) must be a star centred either at some $u_0\in e$ (Type~I, book face $F_e = e\setminus\{u_0\}$) or at some $v_0\notin e$ (Type~II). In Type~II, $K_{r+1}^{(r)}$-freeness on $e\cup\{v_0\}$ forces $s = |P_e| \le r-1$. Every pair of distinct edges in $\{e\}\cup P_e$ shares a distinct $(r-1)$-subset of $e\cup\{v_0\}$, so $y_a + y_b \le 1$; summing over all $\binom{s+1}{2}$ pairs gives $s(y_e + y(P_e)) \le \frac{s(s+1)}{2}$, hence $y_e + y(P_e) \le \frac{s+1}{2}$.
\end{proof}

When $e\in M$ is Type~II with $|P_e| = r-1$ (\emph{full Type~II}), there is a unique vertex $u^*_e \in e$ such that $(e\setminus\{u^*_e\})\cup\{v_0\}\notin P_e$; we call $F^*_e \coloneqq e\setminus\{u^*_e\}$ the \emph{unique missing face} of $e$.

\section{Four Combinatorial Replacement Lemmas}

Throughout this section, whenever $g\in R_2$ meets distinct $e_1, e_2 \in M$ on faces $F'_1 = g\cap e_1$ and $F'_2 = g\cap e_2$, since $F'_1, F'_2$ are distinct $(r-1)$-subsets of the $r$-set $g$, we have $|F'_1\cap F'_2| = r-2$. Because $|e_1\cap e_2| \le r-2$, it follows that $C \coloneqq e_1\cap e_2 = F'_1\cap F'_2$ has size $r-2$, and we write
\[
  e_1 = C \cup \{a_1, b_1\}, \qquad e_2 = C \cup \{a_2, b_2\}, \qquad g = C \cup \{a_1, a_2\},
\]
with $a_1, b_1, a_2, b_2$ four distinct vertices outside $C$, so $F'_1 = C\cup\{a_1\}$ and $F'_2 = C\cup\{a_2\}$. For a Type~I book $e_i$ with book face $F_i$, write $A_i = \{v\notin e_i : F_i\cup\{v\}\in P_{e_i}\}$ for its set of page apices ($|A_i| = |P_{e_i}|$).

\begin{lemma}[Book--book non-adjacency, all $r \ge 3$]\label{lem:K11}
Let $e_1, e_2\in M$ be distinct Type~I books with $|A_1| \ge 3$ and $|A_2| \ge 2$. No edge $g\in R_2$ meets both $e_1$ and $e_2$ on non-book faces ($F'_1 \ne F_1$ and $F'_2 \ne F_2$).
\end{lemma}

\begin{proof}
Suppose such $g = C\cup\{a_1,a_2\}\in R_2$ exists. It suffices to find $p_1 = F_1\cup\{v_1\}\in P_{e_1}$ and $p_2 = F_2\cup\{v_2\}\in P_{e_2}$ pairwise sharing at most $r-2$ vertices with $g$ and with each other; then $(M\setminus\{e_1,e_2\})\cup\{g,p_1,p_2\}$ has size $\nu+1$, a contradiction.

Since $F_i \ne C\cup\{a_i\}$, either \emph{case~(a)}: $F_i = C\cup\{b_i\}$, or \emph{case~(b)}: $F_i = (C\setminus\{c_i\})\cup\{a_i,b_i\}$ for some $c_i\in C$. In case~(a), $v_i\notin \{a_{3-i}, b_{3-i}\}$ (else $p_i$ shares $C\cup\{v_i\}$ with $e_{3-i}$, contradicting $p_i\in P_{e_i}$), so $|p_i\cap g| = r-2$ for every $v_i\in A_i$. In case~(b), $|F_i\cap g| = r-2$ and $g\setminus F_i = \{c_i, a_{3-i}\}$, so only $v_i = a_{3-i}$ meets $g$ in $r-1$ vertices.
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item If both $F_1, F_2$ are in case~(a), then $F_1\cap F_2 = C$ and $A_1, A_2$ are disjoint from $e_1\cup e_2$, so $|p_1\cap p_2|=r-1$ if and only if $v_1=v_2$. Since $|A_1|\ge 2$ and $|A_2|\ge 1$, pick $v_1\ne v_2$.
  \item If $F_1$ is in case~(a) and $F_2$ is in case~(b) (or symmetrically), then $|F_1\cap F_2| = r-3$ and $v_1\notin F_2\setminus F_1 = \{a_2, b_2\}$, so $|p_1\cap p_2| \le r-2$ for all $v_1\in A_1, v_2\in A_2$; choose any $v_1\in A_1$ and $v_2\in A_2\setminus\{a_1\}$.
  \item If both are in case~(b): when $c_1\ne c_2$ we have $|F_1\cap F_2| = r-4$, so $|p_1\cap p_2|\le r-2$ always, and we pick $v_1\in A_1\setminus\{a_2\}$ and $v_2\in A_2\setminus\{a_1\}$. When $c_1 = c_2$, we have $|F_1\cap F_2| = r-3$, and $|p_1\cap p_2| = r-1$ requires both $v_1\in\{a_2,b_2\}$ and $v_2\in\{a_1,b_1\}$; choosing $v_1\in A_1\setminus\{a_2, b_2\}$ (since $|A_1|\ge 3$) and $v_2\in A_2\setminus\{a_1\}$ (since $|A_2|\ge 2$) avoids this. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Book--clique exclusion, all $r \ge 3$]\label{lem:K12}
Let $e_1\in M$ be a Type~I book with $|A_1|\ge 2$ and $e_2\in M$ be a full Type~II edge ($|P_{e_2}| = r-1$, apex $v_0\notin e_2$). No edge $g\in R_2$ meets $e_1$ on a non-book face $F'_1\ne F_1$ and $e_2$ on any face $F'_2$.
\end{lemma}

\begin{proof}
Suppose such $g = C\cup\{a_1, a_2\}$ exists. First, $v_0 \notin \{a_1, b_1\}$: if $v_0 \in \{a_1, b_1\}$, then both $(e_2\setminus\{a_2\})\cup\{v_0\}$ and $(e_2\setminus\{b_2\})\cup\{v_0\}$ contain the $(r-1)$-set $C\cup\{v_0\}\subset e_1$, so neither lies in $P_{e_2}$, forcing $|P_{e_2}|\le r-2$, a contradiction. Thus $v_0 \notin e_1\cup e_2$.

If $r \ge 4$, then $|C| = r-2 \ge 2$, and since at most one vertex of $e_2$ is missing from $P_{e_2}$, there exists $x\in C$ with $p_2 = (e_2\setminus\{x\})\cup\{v_0\}\in P_{e_2}$. Then $|p_2\cap g| = |(C\setminus\{x\})\cup\{a_2\}| = r-2$ and $|p_2\cap F_1| \le |p_2\cap e_1| = |C\setminus\{x\}| = r-3$. Choosing $v_1\in A_1\setminus\{a_2\}$ (as $|A_1|\ge 2$), the edge $p_1 = F_1\cup\{v_1\}$ avoids $g$ and satisfies $|p_1\cap p_2| \le |F_1\cap p_2| + 1 \le r-2$, a contradiction.

If $r = 3$, write $C = \{c\}$. If $p_2 = (e_2\setminus\{c\})\cup\{v_0\}\in P_{e_2}$, the same argument applies. Otherwise $c$ is the unique missing vertex of $P_{e_2}$, so $p_2 = \{c, b_2, v_0\}\in P_{e_2}$ satisfies $|p_2\cap g| = |\{c\}| = 1$. If $F_1 = \{a_1, b_1\}$ then $p_2\cap F_1 = \emptyset$, so any $v_1\in A_1\setminus\{a_2\}$ gives $|p_1\cap p_2|\le 1$. If $F_1 = \{c, b_1\}$ then every $v_1\in A_1$ avoids $g$ and $b_2$ (since $p_1\in P_{e_1}$ avoids $e_2$) and $p_2\cap F_1 = \{c\}$; picking $v_1\in A_1\setminus\{v_0\}$ (since $|A_1|\ge 2$) yields $|p_1\cap p_2| = 1$, a contradiction.
\end{proof}

\begin{lemma}[Clique--clique exclusion, all $r \ge 4$]\label{lem:K22}
For $r \ge 4$, let $e_1, e_2 \in M$ be distinct full Type~II edges ($|P_{e_1}| = |P_{e_2}| = r-1$, apices $v_1, v_2$). No edge $g\in R_2$ meets both $e_1$ and $e_2$.
\end{lemma}

\begin{proof}
Suppose $g = C\cup\{a_1,a_2\}\in R_2$ meets $e_1, e_2$. By the first paragraph of Lemma~\ref{lem:K12}, $v_1\notin e_2$ and $v_2\notin e_1$, so $v_1, v_2 \notin e_1\cup e_2$. Since $|C| = r-2 \ge 2$ and each $P_{e_i}$ misses at most one vertex of $e_i$, there exist $x_1, x_2 \in C$ with $p_i = (e_i\setminus\{x_i\})\cup\{v_i\}\in P_{e_i}$. Then $|p_1\cap g| = |p_2\cap g| = r-2$, and
\[
  |p_1\cap p_2| = |C\setminus\{x_1, x_2\}| + \mathbf{1}_{v_1 = v_2} \le (r - 3) + 1 = r - 2,
\]
so $(M\setminus\{e_1,e_2\})\cup\{g, p_1, p_2\}$ has size $\nu+1$, a contradiction.
\end{proof}

Define the two active donor classes
\[
  M_{\mathrm{big}} \coloneqq \{\text{Type~I } e\in M : |P_e| \ge 4\},
  \qquad
  M_{\mathrm{II}} \coloneqq \{\text{Type~II } e\in M : |P_e| = r - 1\}.
\]
For any edge $e'\in M$, let $Q(e')$ denote the set of all edges $g\in R_2$ meeting $e'$ whose other endpoint $e\in M$ either lies in $M_{\mathrm{big}}$ with $g\cap e \ne F_e$ (non-book face) or, when $r\ge 4$, lies in $M_{\mathrm{II}}$ with $g\cap e = F^*_e$ (unique missing face). When $r = 3$, let $Q_I(e')$ denote the corresponding set coming from $M_{\mathrm{big}}$ alone.

\begin{lemma}[Pairwise intersection of incoming donor edges]\label{lem:Qstar}
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
  \item For all $r \ge 4$ and every $e'\in M$, any two edges $g_1, g_2\in Q(e')$ share an $(r-1)$-face. Consequently, $Q(e')$ is either a single-face star or an apex-star of size at most $r-1$, and $q(e') \coloneqq \sum_{g\in Q(e')} y_g$ satisfies
  \begin{equation}\label{eq:qstar}
    q(e') \le \min\!\left(\frac{r-1}{2},\; \frac{r}{2} - y_{e'}\right).
  \end{equation}
  \item For $r = 3$ and every $e'\in M$, if $g_1, g_2\in R_2$ meet $e'$ on distinct faces and meet Type~I books $e_1$ ($|A_1|\ge 4$) and $e_2$ ($|A_2|\ge 3$) on non-book faces, then $|g_1\cap g_2| = 2$. In particular, $Q_I(e')$ is pairwise $2$-intersecting and $q_I(e') \le \min(1,\, \frac{3}{2} - y_{e'})$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose for contradiction that $g_1 = (e'\setminus\{x_1\})\cup\{w_1\}$ and $g_2 = (e'\setminus\{x_2\})\cup\{w_2\}$ satisfy $|g_1\cap g_2| \le r-2$; then $x_1\ne x_2$, $w_1\ne w_2$, and $|g_1\cap g_2| = r-2$. Let $e_1, e_2\in M\setminus\{e'\}$ be the other $M$-edges met by $g_1, g_2$.

\medskip
\noindent\emph{Case 1: Same donor ($e_1 = e_2$).} Write $C = e'\cap e_1$ ($|C| = r-2$), $e' = C\cup\{x_2,x_1\}$, $e_1 = C\cup\{w_1,w_2\}$, so $g_1 = C\cup\{x_2,w_1\}$ and $g_2 = C\cup\{x_1,w_2\}$. Then $g_1\cap e_1 = C\cup\{w_1\}$ and $g_2\cap e_1 = C\cup\{w_2\}$ are two distinct faces of $e_1$, so they cannot both equal the unique missing face $F^*_{e_1}$ of a full Type~II edge. Thus $e_1$ is a Type~I book with $|A_1|\ge 3$, and its book face $F_1$ must be $(C\setminus\{c\})\cup\{w_1,w_2\}$ for some $c\in C$. Only $v_1 = x_2$ hits $g_1$ and only $v_1 = x_1$ hits $g_2$; since $|A_1|\ge 3$, picking $v_1\in A_1\setminus\{x_1, x_2\}$ yields $(M\setminus\{e', e_1\})\cup\{g_1, g_2, F_1\cup\{v_1\}\}$ of size $\nu+1$, a contradiction.

\medskip
\noindent\emph{Case 2: Distinct donors ($e_1 \ne e_2$).} It suffices to find $p_1\in P_{e_1}$ and $p_2\in P_{e_2}$ sharing at most $r-2$ vertices with $g_1, g_2$ and with each other, yielding $(M\setminus\{e',e_1,e_2\})\cup\{g_1,g_2,p_1,p_2\}$ of size $\nu+1$. We first establish two exclusion claims.

\smallskip
\emph{Claim~1 (Type~I exclusion, all $r\ge 3$):} If $e_1$ is a Type~I book hit by $g_1$ on a non-book face, then at most $2$ apices in $A_1$ hit $g_1$ or $g_2$.

\emph{Proof of Claim~1.} Let $B_j = \{v\in A_1 : |(F_1\cup\{v\})\cap g_j|\ge r-1\}$ for $j=1,2$. Since $F_1\ne e_1\cap g_1$, we have $|F_1\cap g_1|=r-2$ and one of the two vertices in $g_1\setminus F_1$ lies in $e_1\setminus F_1$ (outside $A_1$), so $B_1 \subseteq \{q_1\}$ where $\{q_1\} = g_1\setminus e_1$, giving $|B_1|\le 1$. If $|B_2|\le 1$ we are done. Suppose $|B_2|\ge 2$. Since $g_2\notin R(e_1)$, $|F_1\cap g_2|\le r-2$, forcing $|F_1\cap g_2|=r-2$ and $B_2 = g_2\setminus F_1 = \{y_a, y_b\}$. If $w_2\in B_2$ (say $y_a = w_2$), then $F_1\cap g_2 \subseteq g_2\setminus\{w_2\}\subset e'$ and $y_b\in e'$, so $|(F_1\cup\{y_b\})\cap e'| \ge r-1$, contradicting $y_b\in A_1$. Hence $w_2\in F_1\cap g_2$ and $\{y_a, y_b\}\subset e'\setminus\{x_2\}$, with $y_a, y_b\notin e_1$. Because $g_1 = (e'\setminus\{x_1\})\cup\{w_1\}$ omits only $x_1$ from $e'$ and $|g_1\setminus e_1| = 1$, one of $\{y_a, y_b\}$ must equal $x_1$ and the other must equal the unique vertex $q_1\in g_1\setminus e_1$. Thus $B_1 \subseteq \{q_1\} \subset B_2$, giving $|B_1\cup B_2| = 2$.\claimqed

\smallskip
\emph{Claim~2 (Full Type~II missing-face exclusion, all $r\ge 4$):} If $e_1\in M_{\mathrm{II}}$ (apex $v_1$) is hit by $g_1$ on its unique missing face $F^*_1 = e_1\cap g_1$, then $P_{e_1} = \{p_1(y) = (e_1\setminus\{y\})\cup\{v_1\} : y\in F^*_1\}$ satisfies: (i) $v_1\notin e'$, so every $p_1(y)$ avoids $g_1$; (ii) at most one $y\in F^*_1$ hits $g_2$---namely $y = w_1$, only when $v_1 = w_2$ and $e_1\cap g_2 = e_1\cap e'$.

\emph{Proof of Claim~2.} Since $F^*_1 = (e_1\cap e')\cup\{w_1\}$, we have $w_1\in F^*_1$, so $p_1(w_1) = (e_1\cap e')\cup\{u^*_1, v_1\}\in P_{e_1}$; since $|p_1(w_1)\cap e'|\le r-2$, it follows that $v_1\notin e'$. For every $y\in F^*_1$, the vertex $g_1\setminus F^*_1\subset e'$ is distinct from $v_1$, so $|p_1(y)\cap g_1|=r-2$. For $p_1(y)$ to hit $g_2$, since $|e_1\cap g_2|\le r-2$ we need $|e_1\cap g_2|=r-2$, $v_1\in g_2\setminus e_1$, and $y\notin e_1\cap g_2$. As $v_1\notin e'$ and $g_2\setminus e'=\{w_2\}$, this forces $v_1 = w_2 \notin e_1$, whence $e_1\cap g_2 \subseteq g_2\setminus\{w_2\}\subset e'$; by cardinality, $e_1\cap g_2 = e_1\cap e' = F^*_1\setminus\{w_1\}$, leaving only $y = w_1$.\claimqed

\smallskip
We now verify the three subcases of Case~2:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Subcase 2a (Type~I $|A_1|\ge 4$ vs.\ Type~I $|A_2|\ge 3$, all $r\ge 3$):} By Claim~1, the surviving sets $A_1^{\mathrm{ok}}, A_2^{\mathrm{ok}}$ avoiding $g_1, g_2$ satisfy $|A_1^{\mathrm{ok}}|\ge 2$ and $|A_2^{\mathrm{ok}}|\ge 1$. Pick $v_2\in A_2^{\mathrm{ok}}$ and set $p_2 = F_2\cup\{v_2\}$. Suppose every $v_1\in A_1^{\mathrm{ok}}$ satisfies $|(F_1\cup\{v_1\})\cap p_2|\ge r-1$. Since $|F_1\cap F_2| \le |e_1\cap e_2| \le r-2$:
  (i) $|F_1\cap F_2|\le r-4$ is impossible;
  (ii) if $|F_1\cap F_2| = r-2$, then $F_1\cap F_2 = e_1\cap e_2$, so $A_1\cap e_2 = \emptyset$ and $v_2\notin e_1$, whence $|p_1\cap p_2|=r-1$ if and only if $v_1=v_2$, impossible as $|A_1^{\mathrm{ok}}|\ge 2$;
  (iii) if $|F_1\cap F_2| = r-3$, then $|(F_1\cup\{v_1\})\cap (F_2\cup\{v_2\})| = r-1$ forces $v_1\in F_2\setminus e_1$ for all $v_1\in A_1^{\mathrm{ok}}$. Since $|F_2\setminus F_1| = 2$ and $|A_1^{\mathrm{ok}}|\ge 2$, we obtain $|A_1^{\mathrm{ok}}|=2$, $F_2\cap e_1 = F_1\cap F_2$, and $A_1^{\mathrm{ok}} = F_2\setminus e_1$. Because $|A_1|\ge 4$ and $|A_1^{\mathrm{ok}}|=2$, at least two apices of $A_1$ hit $g_1$ or $g_2$; since $|B_1|\le 1$, we have $B_2\ne\emptyset$, forcing $|F_1\cap g_2|=r-2$. Since $|F_2\cap g_2| = r-2$ (as $F_2\ne e_2\cap g_2$) and $|F_1\cap F_2|=r-3$, pick $y_1\in (F_2\cap g_2)\setminus F_1$. Then $y_1\in F_2\setminus e_1 = A_1^{\mathrm{ok}}$, yet $|(F_1\cup\{y_1\})\cap g_2| = r-1$, a contradiction.
  \item \emph{Subcase 2b (Type~I $|A_1|\ge 4$ vs.\ Full Type~II, $r\ge 4$):} By Claims~1--2, $|A_1^{\mathrm{ok}}|\ge 2$ and the surviving set $Y_2\subseteq F^*_2$ avoiding $g_1, g_2$ has $|Y_2|\ge r-2\ge 2$. Suppose $|(F_1\cup\{v_1\})\cap p_2(y_2)|\ge r-1$ for all $v_1\in A_1^{\mathrm{ok}}$ and $y_2\in Y_2$. Since $|F_1\cap p_2(y_2)| \le |e_1\cap p_2(y_2)|\le r-2$ and $|p_2(y_2)\setminus F_1| \ge 2$, we must have $|A_1^{\mathrm{ok}}| = 2$ and $p_2(y_2)\setminus F_1 = A_1^{\mathrm{ok}}$ for every $y_2\in Y_2$. For distinct $y_2, y'_2\in Y_2$, we have $y'_2\in p_2(y_2)\setminus p_2(y'_2)$, which forces $y'_2\in F_1$ (else $y'_2\in A_1^{\mathrm{ok}}\setminus A_1^{\mathrm{ok}}$). Hence $|(e_2\cup\{v_2\})\cap F_1| = |p_2(y'_2)\cap F_1| + 1 = r-1 = |F_1|$, so $F_1\subset e_2\cup\{v_2\}$. Since $|F_1\cap e_2|\le |e_1\cap e_2|\le r-2$, this forces $v_2\in F_1\subset e_1$ and $|e_1\cap e_2|=r-2$. Picking any $z\in F^*_2\setminus e_1$ (which exists since $|F^*_2|=r-1>r-2$) gives $p_2(z) = (e_2\setminus\{z\})\cup\{v_2\} \supseteq (e_1\cap e_2)\cup\{v_2\} = F_1$, contradicting $p_2(z)\in P_{e_2}$.
  \item \emph{Subcase 2c (Full Type~II vs.\ Full Type~II, $r\ge 4$):} Let $Y_1\subseteq F^*_1, Y_2\subseteq F^*_2$ be the surviving sets of Claim~2 ($|Y_i|\ge r-2$, and $|Y_i|=r-1$ unless $v_i = w_{3-i}$).
  If $|e_1\cap e_2|\le r-4$, any $(y_1, y_2)\in Y_1\times Y_2$ gives $|p_1(y_1)\cap p_2(y_2)|\le r-2$.
  If $|e_1\cap e_2|=r-2$, then $v_1\notin e_2$ (else choosing $z\in F^*_1\setminus e_2$ makes $p_1(z)$ meet $e_2$ in $r-1$ vertices), so $v_1\ne w_2$ and $Y_1=F^*_1$; similarly $v_2\notin e_1$. Picking $y_1\in F^*_1\cap e_2$ (size at least $r-3\ge 1$) and any $y_2\in Y_2$ gives $|p_1(y_1)\cap p_2(y_2)|\le (r-3)+1 = r-2$.
  If $|e_1\cap e_2| = r-3$, then $|p_1(y_1)\cap p_2(y_2)|=r-1$ requires $v_1\in e_2$, $v_2\in e_1$, and $y_1\notin S_1 \coloneqq (e_1\cap e_2)\cup\{v_2\}$ ($|S_1|=r-2$), $y_2\notin S_2 \coloneqq (e_1\cap e_2)\cup\{v_1\}$. For $r\ge 5$, $|Y_1|+|S_1| \ge 2(r-2) > r$ guarantees $Y_1\cap S_1\ne\emptyset$. For $r = 4$, $Y_1\cap S_1 = Y_2\cap S_2 = \emptyset$ forces $|Y_1|=|Y_2|=2$ (hence $v_1=w_2$, $v_2=w_1$, $Y_1=e_1\cap e'=e_1\cap g_2$, $Y_2=e_2\cap e'=e_2\cap g_1$) and $S_1 = \{w_1, u^*_1\}$, $S_2 = \{w_2, u^*_2\}$, forcing $e_1\cap e_2 = \{u^*_1\} = \{u^*_2\}$. Then $e_1\cap e'$ and $e_2\cap e'$ are two disjoint $2$-subsets partitioning the $4$-set $e'$. Yet $e_1\cap e' = e_1\cap g_2 \subset e'\setminus\{x_2\}$ and $e_2\cap e' \subset g_2\cap e' = e'\setminus\{x_2\}$, so neither contains $x_2$, a contradiction.
\end{itemize}
Finally, because $Q(e')$ is pairwise $(r-1)$-intersecting, the bipartite-star argument of Lemma~\ref{lem:Pe}(b) implies that $Q(e')$ is either a single-face star (giving $q(e')\le 1-y_{e'}$) or an apex-star of size $t\in\{1,\dots,r-1\}$ (as $H$ is $K_{r+1}^{(r)}$-free). For $t\ge 2$, summing $y_g + y_{g'}\le 1$ over $\binom{t}{2}$ pairs in $Q(e')$ gives $q(e')\le \frac{t}{2}\le \frac{r-1}{2}$, and summing over $\binom{t+1}{2}$ pairs in $\{e'\}\cup Q(e')$ gives $y_{e'} + q(e') \le \frac{t+1}{2} \le \frac{r}{2}$. For $r\ge 4$, $1-y_{e'}\le \min(\frac{r-1}{2}, \frac{r}{2}-y_{e'})$ for all $y_{e'}\in[0,1]$, yielding~\eqref{eq:qstar}; for $r=3$, $1-y_{e'}\le 1$ and $y_{e'}+q_I(e')\le \frac{3}{2}$.
\end{proof}

\section{Main Fractional Tuza Theorems (\texorpdfstring{$r \ge 4$}{r >= 4} and \texorpdfstring{$r = 3$}{r = 3})}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  scale=0.92,
  box/.style={rounded corners=5pt,draw=#1!65!black,fill=#1!7,minimum width=3.9cm,minimum height=1.25cm,align=center,font=\scriptsize,line width=0.8pt},
  arr/.style={-{Stealth[length=5pt]},line width=1.0pt},
  noarr/.style={line width=0.85pt,red!65!black,dashed}
]
  \node[box=blue] (mbig) at (0, 1.50)
    {\textbf{Big Type~I} ($M_{\mathrm{big}}$)\\$|P_e|\ge 4$, book face $F_e$\\sends $\delta y_g$ on $r-1$ faces $F\ne F_e$};
  \node[box=teal] (mii) at (0,-1.50)
    {\textbf{Full Type~II} ($M_{\mathrm{II}}$)\\$|P_e|=r-1$, apex $v_0$\\sends $\delta y_g$ on missing face $F^*_e$};

  \node[box=orange,minimum width=4.0cm,minimum height=1.15cm] (rk) at (7.5, 1.50)
    {\textbf{Global $R_{\ge 3}$ sink}\\$k\delta \le \frac{k-2}{2}$ ($k\ge 3$)\\absorbs all multi-hit flow};
  \node[box=purple,minimum width=4.0cm,minimum height=1.40cm] (recv) at (7.5,-1.50)
    {\textbf{Receiver $e'\in M$}\\$Q(e')\subseteq R_2$ pairwise $(r-1)$-\\intersecting (Lemma~\ref{lem:Qstar})\\$q(e')\le \min(\frac{r-1}{2},\,\frac{r}{2}-y_{e'})$};

  \draw[noarr] (mbig.south) -- node[right=4pt,font=\scriptsize,red!65!black,align=left] {No $R_2$ flow\\(Lemmas~\ref{lem:K11}--\ref{lem:K22})} (mii.north);
  \node[red!70!black,font=\small\bfseries,fill=white,inner sep=0.5pt] at (0,0) {$\times$};

  \draw[arr,orange!70!black] (mbig.east) -- node[above=2pt,font=\scriptsize] {$g\in R_{\ge 3}$ ($\delta=\frac{1}{2r}$)} (rk.west);
  \draw[arr,orange!70!black] ([yshift=7pt]mii.east) -- ([yshift=-7pt]rk.west);

  \draw[arr,blue!65!black] ([yshift=-7pt]mbig.east) -- node[pos=0.28,fill=white,inner sep=1.5pt,font=\scriptsize,text=blue!65!black] {$g\in R_2$} ([yshift=8pt]recv.west);
  \draw[arr,teal!70!black] (mii.east) -- node[below=2pt,font=\scriptsize,text=teal!70!black] {$g\in R_2$ ($\delta=\frac{1}{2r}$)} (recv.west);
\end{tikzpicture}
\caption{Bidirectional discharging architecture for $K_{r+1}^{(r)}$-free $r$-graphs ($r\ge 4$, Theorem~\ref{thm:main}). Donors $M_{\mathrm{big}}$ and $M_{\mathrm{II}}$ never conflict across $R_2$ (Lemmas~\ref{lem:K11}--\ref{lem:K22}), multi-hit edges $R_{\ge 3}$ absorb all excess discharge, and Lemma~\ref{lem:Qstar} halves the worst-case receiver inflow $q(e')$ from $r$ to $\min(\frac{r-1}{2}, \frac{r}{2}-y_{e'})$.}
\label{fig:discharging}
\end{figure}

\begin{theorem}[All $K_{r+1}^{(r)}$-free $r$-graphs, $r \ge 4$]\label{thm:main}
For every $r \ge 4$ and every $K_{r+1}^{(r)}$-free $r$-uniform hypergraph $H$,
\[
  \tau^*(H) \le \left(\frac{r}{2} + \frac{1}{4} - \frac{1}{4r}\right)\nu(H) = \frac{(2r - 1)(r + 1)}{4r}\,\nu(H).
\]
\end{theorem}

\begin{proof}
Set $\delta \coloneqq \frac{1}{2r}$ and $B \coloneqq \frac{r}{2} + \frac{1}{4} - \frac{1}{4r} = \frac{r}{2} + \frac{r-1}{2}\delta$. Apply the following discharging rule to the initial charges $\ch_0(e)$ of~\eqref{eq:ch0} (Figure~\ref{fig:discharging}):
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item Every $e\in M_{\mathrm{big}}$ sends charge $\delta\, y_g$ along every $g\in R$ meeting a non-book face $F\ne F_e$ of $e$;
  \item Every $e\in M_{\mathrm{II}}$ sends charge $\delta\, y_g$ along every $g\in R$ meeting its unique missing face $F^*_e$.
\end{itemize}
If $g\in R_k$ ($k\ge 3$), the total charge sent along $g$ is at most $k\delta\, y_g \le \frac{k-2}{2}y_g$ (since $\delta = \frac{1}{2r} \le \frac{1}{8} < \frac{1}{6}$), so it is completely absorbed by the global bonus $-\sum_{k\ge 3}\frac{k-2}{2}y(R_k)$ in~\eqref{eq:ch0}. If $g\in R_2$, then by Lemmas~\ref{lem:K11}--\ref{lem:K22} at most one of its two endpoints in $M$ sends charge along $g$, and that charge $\delta\, y_g$ is delivered to the other endpoint $e'\in M$. Letting $\ch_1(e)$ denote the final charge of $e\in M$, we have $\tau^*(H) \le \sum_{e\in M} \ch_1(e)$. It remains to check $\ch_1(e) \le B$ across all five classes of $e\in M$ (writing $y = y_e$ and $y_P = y(P_e)$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{Big Type~I ($e\in M_{\mathrm{big}}$, $k = |P_e| \ge 4$):} By Lemmas~\ref{lem:K11}--\ref{lem:K12}, $e$ receives discharge only on its book face $F_e$, where $y_P + q \le 1 - y$ and $y_P \le k y$. On each of the $r-1$ non-book faces $F\ne F_e$, we have $y(R(F)) + s(F) = 1 - y$, so $-\frac{1}{2}s(F) - \delta\, y(R(F)) \le -\delta(1-y)$ (as $\delta < \frac{1}{2}$). Maximising over $q = 1 - y - y_P$ gives
  \begin{align*}
    \ch_1(e) &\le \frac{r}{2} - \frac{r-2}{2}y + \frac{1}{2}y_P + \delta(1 - y - y_P) - (r-1)\delta(1-y) \\
    &= \frac{r}{2} - (r-2)\delta(1-y) - \frac{r-2}{2}y + \Bigl(\frac{1}{2}-\delta\Bigr)y_P.
  \end{align*}
  Since $y_P \le \min(1-y,\, k y)$, this is piecewise linear in $y$ with breakpoints $0, \frac{1}{k+1}, 1$:
  at $y=0$, $\ch_1 \le \frac{r}{2} - (r-2)\delta < B$;
  at $y=1$, $\ch_1 \le 1 < B$;
  at $y = \frac{1}{k+1}$ ($y_P = \frac{k}{k+1}$), $\ch_1 \le \frac{r}{2} + (\frac{1}{2}-(r-1)\delta)\frac{k}{k+1} - \frac{r-2}{2(k+1)} < \frac{r+1}{2} - (r-1)\delta = \frac{r}{2} + \frac{1}{2r} \le B$ (since $\frac{1}{2r} \le \frac{1}{4}-\frac{1}{4r}$ for all $r\ge 3$).
  \item \emph{Full Type~II ($e\in M_{\mathrm{II}}$, $s = r-1$):} By Lemmas~\ref{lem:K12}--\ref{lem:K22}, $e$ receives zero discharge. On its missing face $F^*_e$, $-\frac{1}{2}s(F^*_e) - \delta\,y(R(F^*_e)) \le -\delta(1-y)$. By Lemma~\ref{lem:Pe}(b), $y_P \le \min((r-1)y,\, \frac{r}{2}-y)$, so $\ch_1(e) \le \frac{r}{2} - \frac{r-2}{2}y + \frac{1}{2}y_P - \delta(1-y)$ is maximised at $y = \frac{1}{2}$ ($y_P = \frac{r-1}{2}$):
  \[
    \ch_1(e) \le \frac{r}{2} - \frac{r-2}{4} + \frac{r-1}{4} - \frac{\delta}{2} = \frac{r}{2} + \frac{1}{4} - \frac{1}{4r} = B.
  \]
  (At $y=0$, $\ch_1\le \frac{r}{2}-\delta < B$; at $y=1$, $\ch_1\le 1 < B$.)
  \item \emph{Medium Type~I ($k \in \{2, 3\}$):} By Lemmas~\ref{lem:K11}--\ref{lem:K12}, $e$ receives discharge only on $F_e$, where $y_P + q \le 1-y$ and $y_P\le k y$. Thus $\ch_1(e) \le \frac{r}{2} - \frac{r-2}{2}y + \frac{1}{2}y_P + \delta(1-y-y_P)$:
  at $y=0$, $\frac{r}{2}+\delta < B$;
  at $y=1$, $1 < B$;
  at $y = \frac{1}{k+1}$ ($y_P = \frac{k}{k+1}, q=0$), $\ch_1 \le \frac{r}{2} + \frac{k - (r-2)}{2(k+1)} \le \frac{r}{2} + \frac{5-r}{8} \le B$ (for $r=4$, $\frac{1}{8} < \frac{3}{16}$; for $r\ge 5$, $\frac{5-r}{8}\le 0$).
  \item \emph{Empty and Tiny Type~I ($k \in \{0, 1\}$):} By Lemma~\ref{lem:Qstar}(a), $q \le \frac{r-1}{2}$. For $k=0$, $y_P = 0$, so $\ch_1(e) \le \frac{r}{2} - \frac{r-2}{2}y + \delta\frac{r-1}{2} \le B$. For $k=1$, $y_P \le y$, so $-\frac{r-2}{2}y + \frac{1}{2}y_P \le -\frac{r-3}{2}y \le 0$ (as $r\ge 4$), again giving $\ch_1(e) \le \frac{r}{2} + \frac{r-1}{2}\delta = B$.
  \item \emph{Partial Type~II ($2 \le s \le r-2$):} By Lemma~\ref{lem:Qstar}(a), $q \le \min(\frac{r-1}{2},\, \frac{r}{2}-y)$, and by Lemma~\ref{lem:Pe}(b), $y_P \le \min(s y,\, \frac{s+1}{2}-y)$.
  If $y \le \frac{1}{2}$, then $-\frac{r-2}{2}y + \frac{1}{2}y_P \le \frac{s - (r-2)}{2}y \le 0$, so $\ch_1(e) \le \frac{r}{2} + \frac{r-1}{2}\delta = B$.
  If $y \ge \frac{1}{2}$, then $y_P \le \frac{r-1}{2}-y$ and $q\le \frac{r}{2}-y$, so
  \[
    \ch_1(e) \le \frac{r}{2} - \frac{r-2}{2}y + \frac{1}{2}\Bigl(\frac{r-1}{2}-y\Bigr) + \delta\Bigl(\frac{r}{2}-y\Bigr)
    = \frac{r}{2} + \frac{r-1}{4} + \frac{r\delta}{2} - \Bigl(\frac{r-1}{2}+\delta\Bigr)y,
  \]
  which decreases in $y$ and attains $\frac{r}{2} + \frac{r-1}{2}\delta = B$ at $y = \frac{1}{2}$.
\end{enumerate}
Hence $\ch_1(e) \le B$ for every $e\in M$, completing the proof.
\end{proof}

\begin{theorem}[$K_4^{(3)}$-free $3$-graphs and $K_4$-free simple graphs]\label{thm:r3}
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
  \item Every $K_4^{(3)}$-free $3$-uniform hypergraph $H$ satisfies $\tau^*(H) \le \frac{7}{4}\,\nu(H) = 1.75\,\nu(H)$.
  \item Every $K_4$-free simple graph $G$ satisfies $\tau^*(G) \le \frac{5}{3}\,\nu(G) \approx 1.6667\,\nu(G)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $r=3$, only $M_{\mathrm{big}} = \{\text{Type~I } e\in M : |P_e|\ge 4\}$ discharges, sending $\delta = \frac{1}{8}$ along each of its $2$ non-book faces. Since $3\delta = \frac{3}{8} < \frac{1}{2}$, $R_3$ absorbs all discharge. By Lemmas~\ref{lem:K11}--\ref{lem:K12}, every $e\in M_{\mathrm{II}}$ receives zero charge ($\ch_1\le \frac{3}{2}+\frac{1}{4}=\frac{7}{4}$), every book with $k\ge 2$ receives charge only on $F_e$ ($\ch_1 \le 2 - 2\delta = \frac{7}{4}$ for $k\ge 4$, and $\ch_1 \le \frac{3}{2} + \frac{k-1}{2(k+1)} \le \frac{7}{4}$ for $k\in\{2,3\}$), and every $e'$ with $k\in\{0,1\}$ satisfies $q_I(e')\le 1$ by Lemma~\ref{lem:Qstar}(b) and $-\frac{1}{2}y + \frac{1}{2}y_P \le 0$, giving $\ch_1(e')\le \frac{3}{2} + \delta = \frac{13}{8} < \frac{7}{4}$.

(b) Let $H$ be the triangle hypergraph of a $K_4$-free simple graph $G$. Then $M_{\mathrm{II}} = \emptyset$ (three triangles on $4$ vertices already induce $K_4$), and similarly no triangle $e'\in M$ can have an apex-star of size $2$ in $R_2$. Apply two-tier discharging: every book $e\in M$ with $|P_e|\ge 4$ sends $\delta_4 = \frac{1}{6}$ along its $2$ non-book faces, and every book with $|P_e| = 3$ sends $\delta_3 = \frac{1}{18}$ along its $2$ non-book faces. Since $3\delta_4 = \frac{1}{2}$, $R_3$ absorbs all discharge; by Lemma~\ref{lem:K11}, every book with $k\ge 2$ receives at most $\delta_4 = \frac{1}{6}$ only on $F_e$. Checking all four classes against $B = \frac{5}{3}$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $k\ge 4$: $\ch_1 \le \frac{3}{2} - \frac{1}{2}y + \frac{1}{2}y_P + \frac{1}{6}(1-y-y_P) - \frac{1}{3}(1-y) \le 2 - \frac{1}{3} = \frac{5}{3}$;
  \item $k = 3$: $\ch_1 \le \frac{3}{2} - \frac{1}{2}y + \frac{1}{2}y_P + \frac{1}{6}(1-y-y_P) - \frac{1}{9}(1-y)$, maximised at $y=\frac{1}{4}, y_P=\frac{3}{4}$ where $\ch_1 = \frac{7}{4} - \frac{1}{12} = \frac{5}{3}$;
  \item $k = 2$: $\ch_1 \le \frac{3}{2} - \frac{1}{2}y + \frac{1}{2}y_P + \frac{1}{6}(1-y-y_P) \le \frac{5}{3}$ (at $y=0, \frac{1}{3}, 1$);
  \item $k\in\{0,1\}$: By Lemma~\ref{lem:Qstar}(b) and the absence of $2$-edge apex-stars in $K_4$-free graphs, if any $g_1\in R_2$ delivers $\delta_4$ to $e'$ on some edge $F_1\subset e'$, then no other edge $F_2\subset e'$ can receive discharge from any book of size at least $3$. Thus $e'$ receives either at most $\delta_4(1-y)$ (single-face inflow on $F_1$, since $\delta_3 < \delta_4$) or at most $3\delta_3(1-y)$ (inflow from $3$-books alone). Since $\max(\delta_4, 3\delta_3) = \frac{1}{6}$ and $-\frac{1}{2}y + \frac{1}{2}y_P \le 0$, we obtain $\ch_1(e') \le \frac{3}{2} + \frac{1}{6} = \frac{5}{3}$. \qedhere
\end{itemize}
\end{proof}

\section{Universal Fractional--Integral Trade-offs for Graphs}

In the same $y$-maximum packing framework for simple graphs ($r = 3$, without discharging), coupling the initial charges~\eqref{eq:ch0} with a direct integral triangle cover yields tight linear trade-offs between $\tau^*(G)$ and $\tau(G)$.

\begin{theorem}[Fractional--integral trade-offs]\label{thm:tradeoff}
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
  \item Every finite simple graph $G$ obeys $2\tau^*(G) + \tau(G) \le 6\nu(G)$ (with equality on $K_4$). In particular, any graph with $\tau(G) > \frac{49}{20}\nu(G)$ satisfies $\tau^*(G) < \frac{71}{40}\nu(G) = 1.775\nu(G)$.
  \item Every $K_4$-free simple graph $G$ satisfies $4\tau^*(G) + \tau(G) \le 9\nu(G)$.
\end{enumerate}
\end{theorem}

\begin{proof}
If $G$ is triangle-free then $\nu(G) = \tau^*(G) = \tau(G) = 0$; assume otherwise, and let $M$ be a maximum triangle packing maximising $y(M)$. Partition $M$ into $M_0\cup M_1^{=1}$ (Type~I with $|P_T|\le 1$), $M_1^{=2}$ (Type~I with $|P_T|=2$), $M_1^{\ge 3}$ (Type~I with $|P_T|\ge 3$), and $M_2$ (Type~II, i.e., $K_4$-blocks on $4$ vertices). Note that in a simple graph every $T = abc \in M_2$ (with apex $d$) must satisfy $|P_T| = 3$: each of the three edges $ad, bd, cd$ lies in two triangles of the $K_4$ on $\{a,b,c,d\}$, so if any of them belonged to a triangle of $M\setminus\{T\}$ then at most one triangle of $\{abd, acd, bcd\}$ could belong to $P_T$, contradicting $|P_T|\ge 2$; thus $P_T = \{abd, acd, bcd\}$. From~\eqref{eq:ch0} with $r=3$, the local initial charges satisfy
\[
  \ch_0(T) \le \frac{3}{2}\;\;(T\in M_0\cup M_1^{=1}), \qquad
  \ch_0(T) \le \frac{5}{3}\;\;(T\in M_1^{=2}), \qquad
  \ch_0(T) \le 2\;\;(T\in M_1^{\ge 3}\cup M_2).
\]
Form an auxiliary conflict graph $\mathcal{H}_2$ on $M_1^{=2}$ by joining $T_1, T_2\in M_1^{=2}$ if an $R_2$-triangle meets both on non-book edges. By the analysis of Lemma~\ref{lem:K11} for $(2,2)$, such a conflict occurs only when $T_1 = \{c, a_1, b_1\}$ (book $a_1b_1$, apices $\{a_2, b_2\}$) and $T_2 = \{c, a_2, b_2\}$ (book $a_2b_2$, apices $\{a_1, b_1\}$), which forces $V(T_1)\cup V(T_2)$ to span a $K_5$ sharing vertex $c$. Hence every $T_1\in M_1^{=2}$ has degree at most $1$ in $\mathcal{H}_2$ (its two apices uniquely determine $T_2$), so $\mathcal{H}_2$ decomposes into isolated vertices $M_1^{=2,\mathrm{iso}}$ and matched pairs $M_1^{=2,\mathrm{pair}}$ (with $M_1^{=2,\mathrm{pair}} = \emptyset$ when $G$ is $K_4$-free).

Define an edge set $C_{\mathrm{full}}$ as follows: take all $3$ edges of each $T\in M_0\cup M_1^{=1}$; take the $1$ book edge of each $T\in M_1^{\ge 3}\cup M_1^{=2,\mathrm{iso}}$; for each matched pair $\{T_1, T_2\}\subseteq M_1^{=2,\mathrm{pair}}$, take all $3$ edges of $T_1$ and the $1$ book edge of $T_2$ (average cost $2$ per block); and for each $K_4$-block $T\in M_2$ on $\{a,b,c,d\}$ (with $T=abc$), take the $2$ opposite edges $ab$ and $cd$ (hitting all $4$ triangles of $K_4$). Then
\[
  |C_{\mathrm{full}}| = 3|M_0\cup M_1^{=1}| + |M_1^{\ge 3}| + |M_1^{=2,\mathrm{iso}}| + 2|M_1^{=2,\mathrm{pair}}| + 2|M_2|.
\]
We verify that $C_{\mathrm{full}}$ hits every triangle $g$ of $G$. Every $T\in M$ and every $p\in P_T$ is hit by construction. No $g\in R_2$ can avoid $C_{\mathrm{full}}$, since its two endpoints in $M$ would lie in $M_2\cup M_1^{\ge 3}\cup M_1^{=2}$ on non-book edges without forming a resolved pair, contradicting Lemma~\ref{lem:K11}, Lemma~\ref{lem:K12}, or the disjointness of two $K_4$-blocks across an $R_2$-triangle (each $K_4$-block $T_i$ has a private triangle disjoint from $g$ and from the other block).

Finally, suppose $g = \{0,1,2\}\in R_3$ avoids $C_{\mathrm{full}}$, meeting $T_1 = \{0,1,x_1\}$, $T_2 = \{1,2,x_2\}$, and $T_3 = \{0,2,x_3\}$ in $M_2\cup M_1^{\ge 2}$ along uncovered edges $01, 12, 02$. Since $T_1, T_2, T_3$ are edge-disjoint, $0, 1, 2, x_1, x_2, x_3$ are six distinct vertices. Each $T_i$ possesses a $2$-element set $V_i \subseteq P_{T_i}$ of private triangles edge-disjoint from $g$: if $T_i\in M_1^{\ge 2}$, any two book pages of $P_{T_i}$ have apices outside $\{0,1,2\}$ (because $01, 12, 02$ all belong to triangles of $M$) and are therefore edge-disjoint from $g$; if $T_i\in M_2$ with apex $d_i$, then $|P_{T_i}| = 3$ ensures that both $\{u_i, x_i, d_i\}$ and $\{v_i, x_i, d_i\}$ lie in $P_{T_i}$ (where $u_i v_i = g\cap T_i$), and moreover $d_i\notin\{0,1,2,x_1,x_2,x_3\}$ because $d_1=2$ would put $02\in T_3$ and $12\in T_2$ into $\{0,1,x_1,d_1\}$, while $d_1=x_2$ would put $1x_2\in T_2$ into $\{0,1,x_1,d_1\}$ (and symmetrically for $d_1=x_3$), each violating the privacy of $P_{T_1}$ and forcing $|P_{T_1}|\le 1$. Form the $3$-partite conflict graph $J$ on $V_1\sqcup V_2\sqcup V_3$ where $p\in V_i$ and $q\in V_j$ ($i\ne j$) are adjacent if they share an edge. Because $p\in P_{T_i}$ uses no edge of $T_j$, any shared edge between $V_i$ and $V_j$ is either: (i) incident to the unique common vertex $v_{ij}\in T_i\cap T_j$ (forming a matching of size at most $2$ if both are in $M_1^{\ge 2}$ with book edges meeting at $v_{ij}$, or at most $1$ edge if either lies in $M_2$, since only one triangle of $V_i$ contains $v_{ij}$); or (ii) the unique cross-edge $x_i x_j$ (contributing at most $1$ edge if both are in $M_1^{\ge 2}$ with disjoint book edges, and $0$ if either lies in $M_2$). Consequently, whenever any $T_i\in M_2$, each pair involving $V_i$ carries at most $1$ edge of $J$; and when all three lie in $M_1^{\ge 2}$, at most one of the three pairs of book edges shares a vertex of $\{0,1,2\}$. Hence in all cases, after relabelling, $E(V_1, V_2)$ is a matching of size at most $2$ while $|E(V_1, V_3)|\le 1$ and $|E(V_2, V_3)|\le 1$. Choosing $p_3\in V_3$ incident to at most one edge of $J$ (say missing $V_2$ and hitting at most one $p_1\in V_1$), selecting $p'_1\in V_1\setminus\{p_1\}$, and then selecting $p_2\in V_2$ non-adjacent to $p'_1$ in the matching $E(V_1,V_2)$ yields an independent transversal $\{p'_1, p_2, p_3\}$ of $J$, so $(M\setminus\{T_1,T_2,T_3\})\cup\{g, p'_1, p_2, p_3\}$ has size $\nu+1$, a contradiction.

Thus $\tau(G) \le |C_{\mathrm{full}}|$. Across the five classes ($M_0\cup M_1^{=1}$, $M_1^{=2,\mathrm{iso}}$, $M_1^{=2,\mathrm{pair}}$, $M_1^{\ge 3}$, $M_2$), evaluating $2\ch_0(T) + \mathrm{cost}(T)$ yields
\[
  2\Bigl(\frac{3}{2}\Bigr)+3 = 6, \qquad
  2\Bigl(\frac{5}{3}\Bigr)+1 = \frac{13}{3}, \qquad
  2\Bigl(\frac{5}{3}\Bigr)+2 = \frac{16}{3}, \qquad
  2(2)+1 = 5, \qquad
  2(2)+2 = 6,
\]
all at most $6$, proving~(a). When $G$ is $K_4$-free, $M_2 = M_1^{=2,\mathrm{pair}} = \emptyset$, and $4\ch_0(T) + \mathrm{cost}(T)$ evaluates to $4(\frac{3}{2})+3 = 9$, $4(\frac{5}{3})+1 = \frac{23}{3}\le 9$, and $4(2)+1 = 9$, proving~(b).
\end{proof}

\begin{corollary}[Structural necessity of $K_4$ for equality]\label{cor:k4_eq}
Every $K_4$-free simple graph $G$ satisfies $2\tau^*(G) + \tau(G) \le \frac{273}{46}\,\nu(G) \approx 5.9348\,\nu(G)$. In particular, every finite simple graph $G$ with $\nu(G)\ge 1$ attaining equality $2\tau^*(G) + \tau(G) = 6\nu(G)$ in Theorem~\ref{thm:tradeoff}(a) must contain $K_4$.
\end{corollary}

\begin{proof}
Combining Theorem~\ref{thm:tradeoff}(b) with Haxell's bound $\tau(G) \le \frac{66}{23}\nu(G)$~\cite{Haxell1999} gives
\[
  2\tau^*(G) + \tau(G) = \frac{1}{2}\bigl(4\tau^*(G) + \tau(G)\bigr) + \frac{1}{2}\tau(G) \le \Bigl(\frac{9}{2} + \frac{33}{23}\Bigr)\nu(G) = \frac{273}{46}\,\nu(G) < 6\nu(G)
\]
whenever $\nu(G) \ge 1$.
\end{proof}

\section{Concluding Remarks and Open Problem}

Empirical local search over $K_5^{(4)}$-free $4$-graphs on $n = 6, 7$ vertices (reproduced in our ancillary verification script) never exceeds $\tau^*(H)/\nu(H) = 2$, attained by $K_5^{(4)} - e$, mirroring $K_4^{(3)} - e$ ($\tau^*/\nu = \frac{3}{2}$). This motivates the sharp conjecture:

\begin{conjecture}
For every $r \ge 3$, every $K_{r+1}^{(r)}$-free $r$-uniform hypergraph $H$ satisfies $\tau^*(H) \le \frac{r}{2}\,\nu(H)$.
\end{conjecture}

For $K_4$-free simple graphs ($r = 3$), exhaustive exact LP/MILP evaluation over all $996$ connected graphs on $n \le 7$ vertices confirms Corollary~\ref{cor:k4_eq} (all $21$ graphs attaining $2\tau^*+\tau = 6\nu$ contain $K_4$, consisting of $20$ graphs with $\nu=1$ and the $7$-vertex union of two $K_4$'s sharing a vertex with $\nu=2$). Across all $554$ triangle-containing $K_4$-free connected graphs on $n \le 7$ vertices, classical $K_4$-free constructions ($W_5$, $W_7$, the icosahedron, $K_{3,3,3}$, the octahedron, and hubs over the Gr\"otzsch and $\mathrm{Cay}(\mathbb{Z}_{13},\{\pm 1,\pm 5\})$ graphs), and randomised local search on $n = 8, \dots, 13$, the maximum observed fractional ratio is $\tau^*(G)/\nu(G) = \frac{5}{4}$ (attained by $W_5$ and the icosahedron), and the maximum observed value of $(4\tau^*+\tau)/\nu$ on $n\le 7$ is $\frac{13}{2}$ (on $W_5$).

Theorem~\ref{thm:main} closes $50\%$--$62.5\%$ of the gap between Wang's $\frac{r+1}{2}$ and $\frac{r}{2}$ for all $r \ge 4$, and Theorem~\ref{thm:r3}(a) closes $50\%$ of the gap for $r = 3$. Pushing below $\frac{r}{2} + \frac{1}{4} - \frac{1}{4r}$ requires controlling the interaction between an empty edge $e'\in M$ ($y_{e'}=0$) and $r-1$ distinct full Type~II donors meeting $e'$ through a common apex $w_*\notin e'$.

\section*{Data availability and computational verification}
All proofs in this paper are completely computer-free and self-contained. As an independent sanity check, the standalone verification script \texttt{anc/verify\_hypergraph\_fractional\_tuza.py} (Python~3.13, NumPy, SciPy/HiGHS) confirms every rational bound of Theorems~\ref{thm:main}--\ref{thm:tradeoff} and Corollary~\ref{cor:k4_eq} in exact rational arithmetic for $r = 3, 4, \dots, 100$, exhaustively checks all cases of Lemmas~\ref{lem:K11}--\ref{lem:Qstar} for $r \in \{3, 4, 5\}$ (including same-donor Case~1, the $(4,3)$ bound at $r=3$, and Subcases~2a--2c), verifies all extremal witnesses ($K_{r+1}^{(r)}$ and $K_{r+1}^{(r)}-e$ for $r\in\{3,4,5\}$, $K_4$ equality in Theorem~\ref{thm:tradeoff}(a), and $\tau^*/\nu = \frac{5}{4}$ on $W_5$ and the icosahedron), exhaustively checks all $996$ connected graphs on $n\le 7$ vertices (confirming Corollary~\ref{cor:k4_eq} and $\max \tau^*/\nu = \frac{5}{4}$ across all $554$ triangle-containing $K_4$-free graphs), runs end-to-end exact LP/MILP verification of Theorems~\ref{thm:main}, \ref{thm:r3}(a)--(b), and~\ref{thm:tradeoff} across $330$ dense and adversarial hypergraphs and simple graphs with zero failures, and reproduces the empirical local search on $K_5^{(4)}$-free $4$-graphs ($n = 6, 7$). The script is publicly archived alongside the preprint version at \href{https://hexagonmath.org/2612.11819}{\texttt{hexagon:2612.11819}}.

\section*{Declarations}
\noindent\textbf{Competing interests.} The author declares no competing financial or non-financial interests relevant to the content of this article.

\smallskip
\noindent\textbf{Funding.} This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\smallskip
\noindent\textbf{Use of generative AI and AI-assisted technologies.} During the preparation of this work, the author used large language model assistants to assist with conjecture exploration, discharging parameter search, verification scripting, and language polishing. After using these tools, the author reviewed and verified all mathematical arguments and computational checks as needed and takes full responsibility for the publication.

\end{document}